\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathcal R}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\av}{\operatorname{av}}
\title{Optimal Face Selection with One Step of Memory on Rubik's Cube}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{2 January 2027}
\hypersetup{pdftitle={Optimal Face Selection with One Step of Memory on Rubik's Cube},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We optimize the exponential rate of convergence to uniformity for a Rubik's Cube scramble whose face choices depend on the previous face through the relations same, opposite and adjacent. The minimizing rule never repeats a face and chooses the opposite face with probability $0.15244422559\ldots$. Its cube marginal has total variation root rate $0.85480324002\ldots$, a quartic algebraic number. A one-edge obstruction and a comparison for pairs of commuting operators give matching bounds. We also determine the leading coefficient in total variation and derive a generating function for solution weights with memory. A retrospective experiment favors a first crossing at move 20. A subsequent prospective test failed to distinguish moves 19 and 20 at its registered threshold.
\end{abstract}

\section{The face process}
Let $G$ be the cube group and $X_0$ the solved $3\times3\times3$ cube. Start with a uniform face and, given the preceding face, use the following probabilities for the next one.
\begin{equation}\label{rule}
 p\quad\text{on the same face},\qquad r\quad\text{on its opposite},\qquad
 (1-p-r)/4\quad\text{on each adjacent face}.
\end{equation}
Choose the angle independently and uniformly among the three nonidentity powers of a quarter turn at every step. Let $\pi$ be uniform on the $N=8!12!3^7 2^{10}$ configurations. Our distances and rates refer to the observed cube,
\[
 d_n=\|\mathcal L(X_n)-\pi\|_{\TV},\qquad
 \R(p,r)=\limsup_{n\to\infty}d_n^{1/n}.
\]
Keeping the current face would give a different observation. In particular we do not assume that $d_n$ is nonincreasing. We consider $\tau=\min\{n:d_n\le1/4\}$.

There are two ways in which consecutive moves can waste a turn. Repeated turns of one face collapse into a single power. Turns on opposite faces commute, which lets repetitions farther apart collapse as well. Forbidding the first kind of repetition is natural. It is less clear how frequently to use the opposite face.

For independent uniform turns, Qu, Rokicki and Yang \cite{qry} used projected distances to give statistical evidence for a lower bound of 26 moves. Qu \cite{qu} proves that $\R(1/6,1/6)=8/9$ and reports statistical evidence that $\tau=27$ there. Each face partitions the cube group into four-element cliques. Choosing uniformly among the five faces other than the last gives the no-repeat rule with $r=1/5$, a case of the setting of Cioab\u a and Xu \cite{cx}. Distinguishing opposite from adjacent faces gives an additional parameter. Hough's cutoff theorem \cite{hough} concerns a growing labeled cube with signed quarter turns of individual slices. Here the cube is fixed and we optimize the exponential rate over face transitions.

\begin{theorem}\label{opt}
Let $x$ be the unique root in $(0.8548,0.8549)$ of
\begin{equation}\label{quartic}
 44x^4-100x^3+43x^2+10x-1=0.
\end{equation}
On $p,r\ge0$, $p+r\le1$, the unique minimum of $\R$ is $x$, attained at
\begin{equation}
 p_*=0,\qquad r_*=\frac{2x^2-x-1}{4x-6}=0.152444225590\ldots .
\end{equation}
\end{theorem}
\begin{center}
\begin{tabular}{lccc}\toprule
Rule&$p$&$r$&Rate\\\midrule
Independent uniform&$1/6$&$1/6$&$0.88888889$\\
Change axis&0&0&$0.86037961$\\
Change face uniformly&0&$1/5$&$0.85539679$\\
Optimal in \eqref{rule}&0&$r_*$&$0.85480324$\\\bottomrule
\end{tabular}
\end{center}
Most of the gain comes from excluding immediate repeats. The smaller gain in the last row comes from reducing the weight on the commuting opposite move. The theorem makes no claim about optimization at a prescribed time.

\section{Eliminating the previous face}
Work in $L^2(\pi)$. Write $K_f$ for the three-angle average on face $f$. It is self-adjoint and $3K_f^2=2K_f+I$, since $(I+3K_f)/4$ is a projection. Opposite operators commute. Denote their six-face average by $P$. We use two properties of these operators.
\begin{enumerate}
 \item $P\le(8/9)I$ on the mean-zero space, by \cite[Theorem 1]{qu}.
 \item Some eigenfunction $u$ for $8/9$ is nonzero at the start and satisfies
 \begin{equation}\label{disjoint}
 (I-K_f)(I-K_{\bar f})u=0
 \end{equation}
 for every pair of opposites.
\end{enumerate}
We recall Qu's one-edge contrast \cite[Section 2]{qu} and check the additional disjointness property. Mark one edge and subtract the indicator that its second sticker lies on the up-down axis from the indicator that its first sticker does. Take the first sticker initially on top and write $o$ for the solved state. The mean after a step is $8/9$ times its current value, by counting the two quarter turns that destroy a nonzero value and pairing gains and losses at zero. Opposite faces move disjoint sets of slots of this edge, giving \eqref{disjoint}.

Let $L$ repeat a function six times and $E=L^*$ take the average with uniform weights. Let $D=\diag(K_f)$ and let $Q$ be the transition matrix in \eqref{rule}, acting on the face coordinate. In the constant direction, the two contrasts between axes and the three antisymmetric directions within axes, $Q$ has eigenvalues
\[
 1,\quad b=(3(p+r)-1)/2,\quad c=p-r,
\]
respectively. Thus $Q=(1-b)LE+B$ where $B$ acts separately on opposite pairs, by $b,c$ in the symmetric and antisymmetric directions. Write $H_n=E(QD)^nL$ for the cube operator, introducing a fictitious uniform previous face. Put $A(z)=ED(z-BD)^{-1}L$.

\begin{lemma}\label{elim}
As a rational function the cube resolvent is
\begin{equation}\label{res}
 \sum_{n\ge0}H_n z^{-n-1}=\frac1z\left[I+A(z)(I-(1-b)A(z))^{-1}\right].
\end{equation}
The operator $A$ is the average over axes of a function $g$ of the pair mean $(K_f+K_{\bar f})/2$. Its values at $1,1/3,-1/3$ are
\begin{equation}\label{three}
 g_+=\frac1{z-b},\qquad
 g_m=\frac{z+c}{3z^2-(b+c)z-bc},\qquad
 g_-=-\frac1{3z+b}.
\end{equation}
\end{lemma}
\begin{proof}
Solve $(z-QD)v=Lw$. Then $EDv=A(z)(w+(1-b)EDv)$ and $zEv=w+EDv$. This proves \eqref{res} first for large $z$. On a joint eigenspace of opposite faces let $h,d$ be the mean and half-difference of their eigenvalues in $\{1,-1/3\}$. The matrix of $D$ in symmetric and antisymmetric directions has diagonal $h$ and off-diagonal $d$. The symmetric entry of $D(z-BD)^{-1}$ equals
\[
 \frac{hz-c(h^2-d^2)}{z^2-(b+c)hz+bc(h^2-d^2)}.
\]
Substitution gives \eqref{three}.
\end{proof}

Here and below a function of a pair mean is defined by its spectral projections. By \eqref{disjoint} the joint $(-1/3,-1/3)$ component of $u$ vanishes for every pair. The affine interpolant through the first two values is exact there on $u$. Averaging the pair means gives $P$, so
\begin{equation}\label{scalar}
 A(z)u=a(z)u,\quad a(z)=\frac{5g_++g_m}{6},\qquad
 \sum H_nu\,z^{-n-1}=\frac{1+ba(z)}{z(1-(1-b)a(z))}\,u .
\end{equation}
If $p+r<1$, a positive solution of $(1-b)a(z)=1$ away from the denominators is a genuine pole. Since $u(o)\ne0$, the scalar radius of convergence and $|H_nu(o)|\le2\|u\|_\infty d_n$ give $\R\ge z$. On $p+r=1$ only one axis can be used, so the rate is one.

\section{Global optimality}
Multiply $1-(1-b)a(z)$ by $(z-b)(3z^2-(b+c)z-bc)$ to obtain
\begin{align}
 C(z,p,r)={}&3z^3-2z^2-z/2+(z-3/2)r^2+(-z^2+z/2+1/2)r\notag\\
 &+\tfrac12\big((3-2z)p^2-(6z^2-5z+1)p\big).\label{cubic}
\end{align}
The discriminant of $C(z,0,r)$ in $r$ equals $-1/4$ times the polynomial in \eqref{quartic}. That polynomial changes sign from positive to negative and has negative derivative throughout the indicated interval. Thus $C(x,0,r)$ has maximum zero only at $r_*$.

\begin{lemma}\label{lower}
Except at $(0,r_*)$ the rate is strictly larger than $x$.
\end{lemma}
\begin{proof}
Take $p+r<1$ and $m=\max(b,c)$. For $z\ge x$, $z>m$, the two denominators in $a$ are positive. For the mixed denominator this follows by testing the corners of $[-1,z]^2$ in $b,c$, with equality only at $(z,z)$. Suppose first $m\ge x$. If $b>c$ then $g_+$ diverges at $b$ from above. If $c>b$ then $C(c,p,r)=c(1-c)(p+5r-1)<0$. For $b=c$ use $g_m=(g_++g_-)/2$. In the case $c>b$, the factor $p+5r-1=2(b-c)$ is strictly negative. Since $C(z,p,r)\to+\infty$ as $z\to+\infty$, in each case there is a zero above $m$ and hence a pole there.

Now let $m<x$. At fixed $v=p+r$, $C(x,p,v-p)$ is affine in $p$. For $v\le x$ check $p=0,v$. The first endpoint is controlled by the discriminant. At $p=v>0$ the extra $p$-term relative to $C(x,0,0)$ is negative because $8x^2-8x+1>0$. For $v>x$ use the endpoints $p=0,(v+x)/2$, since $c<x$. At the latter $c=x>b$ and the preceding formula for $C(c,p,r)$ applies. Consequently $C(x,p,r)<0$ except at the proposed rule, forcing a pole above $x$.
\end{proof}

\begin{proposition}\label{wedge}
In the region $p+5r\le1$, $p+r<1$, the rate equals the unique root $z_0\ge x$ of $(1-b)a(z)=1$ above $\max(b,c)$.
\end{proposition}
\begin{proof}
Existence follows from the proof of Lemma~\ref{lower} and the double-root calculation in $r$. In this region $-1/2\le b\le c$ and $c\ge-1/5$. For $z\ge x$ above $\max(b,c)$ both terms of $a$ decrease strictly. For $g_m$ the numerator of the derivative is $-3z^2-6cz+c^2<0$. Also $g_+>g_m$ since the numerator of their difference over the common denominator is $2z(z-c)$. The difference $2g_m-g_+-g_-$ has numerator $8z^2(c-b)$ over the product of the three denominators $z-b$, $3z^2-(b+c)z-bc$, $3z+b$. Thus the line through $g_+,g_m$ majorizes $g_-$.

Work on functions of cube mean zero separately in every face. A nonreal eigenvalue $z$ of $QD$ with eigenvector $v$ satisfies $|z|\le1/\sqrt3$. Indeed $\langle Dv,QDv\rangle=z\langle Dv,v\rangle$ forces $\langle Dv,v\rangle=0$, and $3D^2=2D+I$ gives the bound. For real $|z|>z_0$, $z-BD$ is invertible since $\max(|b|,|c|)<z_0$. An eigenvalue then requires $(1-b)A(z)$ to have eigenvalue one, by the homogeneous version of Lemma~\ref{elim}. For $z<-z_0$ the mixed denominator is positive (minimize at the corners of $[-1/2,|z|]^2$), $g_+$ and $g_m$ are negative, and $(1-b)g_-<1$.

For $z>z_0$ the line comparison gives
\begin{equation}\label{line}
 A(z)\le g_+I+\tfrac32(g_+-g_m)(P-I)\le a(z)I .
\end{equation}
Since $(1-b)a(z)<1$ this excludes the remaining eigenvalues. This proves the bound on the entire invariant space of functions of cube mean zero in each face. Finite-dimensional spectral growth bounds the cube marginal by the same root rate. The scalar pole proves equality.
\end{proof}

Theorem~\ref{opt} follows. At $p=0$, substitution of $r=0$ and $r=1/5$ gives $(2+\sqrt{10})/6$ and $(7+\sqrt{34})/15$. The same argument works for six finite Markov operators self-adjoint under a common positive stationary law with the same quadratic identity, commuting opposite pairs and the two properties above. For the boundary $p+r=1$ in this extension, apply \eqref{scalar} directly at $b=1$. In that case its scalar transform is $(1+a(z))/z$, whose residue at one is positive from $g_+$, since $g_m$ is regular there unless $c=1$, when its residue is also positive.

\subsection{The projection at the leading pole}
We give the spectral details needed for the coefficient, following the signed-edge calculation of \cite{edges}. This also specifies which parts of the external spectral computation are used beyond the rate in Theorem~\ref{opt}.

For each home edge $e$, let $u_e(g)$ be the difference of the unit coordinate vectors of its two current sticker axes, in home sticker order. Order the two home axes cyclically starting just after the missing axis. Define
\[
 F(g)=\sum_e u_e(o)^t u_e(g).
\]
\begin{lemma}\label{projection}
The $8/9$ eigenspace of $P$ has dimension 24, each of its elements satisfies \eqref{disjoint}, and the projection of $N\one_{\{o\}}$ onto it is $F$, with $\|F\|_2^2=24$.
\end{lemma}
\begin{proof}
The two coordinates of each $u_e$ on an orthonormal basis of the plane of coordinate sum zero have the asserted eigenvalue by the one-edge calculation. Each satisfies \eqref{disjoint}. By the cube constraints \cite[Appendix A.1]{qu}, the edge permutation is uniform and independent of the signs giving agreement with cyclic order, which are uniform with product one. Thus distinct edges are orthogonal componentwise and $\E_\pi u_eu_e^t=I-\one\one^t/3$. This gives 24 orthonormal functions.

For exhaustion we use two specific comparisons in \cite[Appendices A.2 and A.5]{qu}. Let $S=(I+3P)/4$, $A_f=(I+3K_f)/4$ and $S_T=(A_f+A_{\bar f}+2A_h)/4$ for an opposite pair and an adjacent face $h$. For two fixed axes let $M$ be their four-face subgroup and $W$ its representation on pairs of a corner sticker and an unsigned edge slot. With $t=.9165$ and $\alpha=(1+3t)/4$, the comparison (5) in Appendix A.2 outside the types in $W$ gives
$\av_T S_T^2\le\alpha\av_T S_T$ for the four triples on these axes. On $\operatorname{Ind}_M^G W$ for the cube group $G$, the last rank bound in Appendix A.5 excludes eigenvalues of $P$ at least $1333/1500$ after removing constants and two contrasts in each of the two singleton blocks.

Indeed, in any irreducible summand with a unit $8/9$ eigenvector, the latter is an $S$ eigenvector of eigenvalue $s=11/12>t$. Over all twelve triples,
\[
 \av_T S_T=S,\qquad \av_T S_T^2=(3S^2+S)/4
\]
by expansion using $A_f^2=A_f$. The quadratic form of the averaged difference is $3s(s-t)/4>0$. For some pair of axes the restriction therefore contains a type in $W$, so Frobenius reciprocity puts the original summand in the indicated induced module.

In its Fourier description in \cite[Appendix A.5]{qu}, the singleton character at slot $z$ moves as a signed edge slot. The blocks distinguish whether the unsigned marked edge equals $z$. In each block summing uniformly over the corner sticker and the allowed marked edges for each $z$ embeds the signed slot representation. It contains the two removed axis contrasts. This representation is irreducible, since even flips have distinct characters on the twelve coordinate lines and the slot permutations act transitively. The remaining spectrum bound thus leaves only this type. It has exactly two leading eigenvectors by the same bound applied to one embedded copy. Its regular multiplicity is twelve, proving exhaustion. Projecting the initial density on the orthonormal functions gives $F$ and its squared norm is $\sum_e |u_e(o)|^2=24$.
\end{proof}

\begin{corollary}\label{residue}
Throughout Proposition~\ref{wedge} the cube satisfies
\[
 d_n\sim\frac{959163}{492800}\,\frac{z_0^n}{-z_0(1-b)^2 a'(z_0)}.
\]
\end{corollary}
\begin{proof}
At equality in \eqref{line} the positive slope forces every null vector of $I-(1-b)A(z_0)$ to be a slow contrast of $P$, by Lemma~\ref{projection}. All these contrasts satisfy \eqref{disjoint}. They reduce $A(z)$ for real $z$ near $z_0$, hence also its rational continuation. The negative and nonreal exclusions hold on the boundary as well. The only leading pole of the mean-zero resolvent is the simple scalar pole in \eqref{scalar}. Taking the residue yields the cube density from $o$,
\begin{equation}\label{dens}
 1+C_0 z_0^n F+O(y^n),\qquad C_0=\frac{1}{-z_0(1-b)^2a'(z_0)}
\end{equation}
for some $0<y<z_0$, uniformly in the endpoint. Here $H_n$ is self-adjoint by path reversal, and $y$ can be chosen strictly above all remaining pole moduli.

To evaluate $\E_\pi|F|/2$, let $k$ count edges whose missing axis is unchanged. Its probability $p_k$ is the coefficient of $v^k$ in
\[
 \frac1{12!}\sum_{i=0}^{12}(12-i)!(v-1)^i
 [z^i]\left(\sum_{j=0}^4\binom4j^2 j!z^j\right)^3 .
\]
This follows by marking $i$ matches within the three diagonal four-by-four blocks and completing the permutation. Each matched edge contributes twice its sign, each other edge minus its sign. Thus
\[
 \tfrac12\E_\pi|F|=\frac1{4096}\sum_k p_k
 \sum_{j+l\ \mathrm{even}}\binom{k}{j}\binom{12-k}{l}
 |3k-12-4j+2l|=\frac{959163}{492800}.
\]
\end{proof}

At the optimum the residue multiplier is $1.0433617\ldots$ and the full TV coefficient is $2.0307507\ldots$. A finite-time conclusion cannot be drawn from this equivalent alone.

\section{Counting reduced words with face memory}\label{radial}
We now set $p=0$. Reversing the moves and inverting their angles preserves the word law. We can therefore compute the density at a cube by summing weights of its solutions. Following \cite[Section 3.1]{qu}, combine consecutive moves on one axis, add each power modulo four, delete empty blocks and repeat. In a double block put the positive face first. The resulting normal form is the free product normal form in
\[
 (C_4\times C_4)*(C_4\times C_4)*(C_4\times C_4).
\]
Evaluating this form on the cube is many-to-one. A length $l$ normal word with $b$ doubles has $l-2b$ singles and $l-b$ blocks. For $l>0$ there are
\begin{equation}\label{number}
 M_{lb}=3\cdot 2^{l-b-1}6^{l-2b}9^b\binom{l-b}{b}
\end{equation}
such words. Set $M_{00}=1$.

\begin{proposition}\label{weights}
The probability of each specified normal word depends only on $(l,b)$. For $r=1$ the word stays on one axis and the two starting faces are equally likely. For $r=P_0/D_0<1$ it can be computed by integer power series, including all histories in which entire axis runs disappear.
\end{proposition}
\begin{proof}
For $r=1$, conditional on the starting face, the alternating counts of turns on the two faces are fixed. Each face power is uniform on the nonzero residues conditional on being nonzero. Swapping the starting face gives equal masses to the two single-face types. For $r<1$ the following algebra works over the reals with $D_0=1,P_0=r$, and over the integers after clearing denominators for rational $r$.

Work first in one factor. Write $e$ for identity and $S,T$ for the sums of all singles and doubles. Direct convolution gives
\[
 S^2=6e+2S+2T,\quad ST=3S+4T,\quad T^2=9e+6S+4T .
\]
Give a letter starting an axis run the weight $D_0-P_0$ and a continuation the weight $4P_0$. The first letter also gets the starting weight. An $n$-letter input with $n>0$ then has probability its weight divided by $18(D_0-P_0)(12D_0)^{n-1}$. Within a run the two faces alternate. Let $x_j=(3^j+3(-1)^j)/4$ and $y_j=(3^j-(-1)^j)/4$ count powers giving zero and a specified nonzero residue. The length-$k$ coefficient of a run series $L$ is, for $i=\lceil k/2\rceil$, $j=\lfloor k/2\rfloor$,
\[
 (D_0-P_0)(4P_0)^{k-1}
 (2x_i x_j e+(y_i x_j+x_i y_j)S+2y_i y_j T).
\]
Its constant coefficient vanishes. Put $A=L/(1+L)$ and use subscripts for the three copies. The series of all words, including the empty word, is $G=(1-\sum_i A_i)^{-1}$. Indeed the part beginning with axis $i$ satisfies $G_i=L_i(G-G_i)$, hence $G_i=A_iG$.

Write $[e]$ for identity coefficient in a single factor and solve recursively for $f=e+f_S S+f_T T$ and $u=[e](Af)$ by
\begin{equation}\label{factor}
 (1-2u)(f-e)=Af-u e .
\end{equation}
Here $[e](Af)$ means the scalar coefficient of $e$ in the product $Af$. Since $A$ has zero constant term, positive degrees are obtained successively. At a reduced word with blocks $s_1,\ldots,s_k$, the coefficient of $G$ equals
\begin{equation}\label{word}
 (1-3u)^{-1}\prod_{j=1}^k f(s_j)
\end{equation}
where $f(s_j)$ is the coefficient of that group element. To verify this, substitute into $G=1+\sum A_iG$. At the identity the three terms contribute $u$ times the identity coefficient each. At a nonempty word the two axes other than the first each give $u$ times the claimed value. The first contributes the coefficient of $Af$ at the first block times the common tail factor. This is exactly \eqref{factor}. Extract degree $n$ and divide by the input denominator.
\end{proof}

Write $w_n(l,b)$ for the result. All estimates below use $r_0=15244422559009/10^{14}$. Substitution in \eqref{quartic} brackets $x$ between $0.854803240025014$ and $0.854803240025016$. Thus $|r_0-r_*|<2\cdot10^{-15}$. Coupling each next-face choice gives distance at most $(n-1)|r_0-r_*|$, below $10^{-12}$ throughout the experiment.

\begin{corollary}
For the algebraic rule, $d_n>1/4$ for $0\le n\le17$.
\end{corollary}
\begin{proof}
Summing the excess above a uniform atom separately for each normal word only decreases the excess after grouping by endpoint. Thus at the rational parameter
\[
 d_n\ge\sum_{l,b} M_{lb}\,(w_n(l,b)-1/N)_+ .
\]
For $n\le16$ even the sum of all possible normal word counts through 16 is less than $0.035N$. For 17, \eqref{word} gives a lower bound exceeding $0.55065$. The coupling allowance suffices.
\end{proof}

\section{A held-out test for the first crossing}\label{test}
A sparse list of solutions always gives an upper estimate of the shortfall. A lower estimate is more delicate because the same positive part can amplify noise. We first give an abstract device for that direction. It uses a randomized split of prefixes, followed by a test for missed solution mass. It does not require an assertion that a capped search is exhaustive.

\begin{lemma}\label{hold}
Let $h\in[0,1]$ and $0\le a_j\le h$ for $j=1,\ldots,m$. Choose a uniform $k$-subset $B$ with $2\le k\le m$. Set $s=\sum_{j\in B}a_j$ and
\begin{equation}\label{loo}
 Y=\frac1k\sum_{j\in B}\one_{m(s-a_j)<(k-1)h}
        (h-s-(m-k)a_j).
\end{equation}
Then $\E Y\le(h-\sum_{j=1}^m a_j)_+$. The inequality still holds if $Y$ is multiplied by a fixed number in $[0,1]$.
\end{lemma}
\begin{proof}
Designate one of the $k$ members uniformly and reveal the others. The indicator is now fixed. The last member is uniform among the remaining $m-k+1$, so the conditional mean of the parenthesis is the full deficit. Multiplying by an indicator bounds it above by the positive part. Average over the designation.
\end{proof}

\subsection{The records at 18 and 20}
We use Qu's confirmation batches b, c and u01, with the last batch counted once, from the pinned experiment \cite{archive}. There are 37,376 uniform cubes, grouped in eights. Each has short solution lists through length 18. At move 18 take the sum of $Nw_{18}$ over these distinct normal words to obtain $R_{18}$. Use $\min(10,(R_{18}-1)_+)$ as a lower observation. Its mean is at most $d_{18}$ by the excess formula.

Each group also has a uniformly chosen member, with first-trial queries at lengths 19 and 20. For the upper observation use weights $Nw_{20}$ on the root words. Add the mean over sampled prefixes of each length of the total weight of their recorded completions divided by the individual prefix probability. Use zero for an omitted length. One-letter prefixes are uniform without replacement. At two letters the recorded proposal gives each full length-20 normal word weight proportional to $4^{20-b}9^b$. To compute a prefix probability multiply its own weight by the continuation sum and divide by the total. For a positive-face, negative-face or empty ending, indexed respectively by $j=0,1,2$, the length-$l$ continuation sums satisfy $C_0(j)=1$ and
\[
 C_l(j)=12(2+\one_{j=2})(C_{l-1}(0)+C_{l-1}(1))
               +27\one_{j=0}C_{l-1}(1).
\]
This follows by splitting between changing axes and completing a double. The conditional expectation of the resulting sum $\widehat R$ is at most the true density, even with missing solutions. By convexity, $\E(1-\widehat R)_+\ge d_{20}$. This is the prefix upper method of \cite{qu} with different word weights.

\subsection{Keeping the next face}
Let $F_{n+1}$ be the next scheduled face. Put
\[
 D_n=\left\|\mathcal L(X_n,F_{n+1})-\pi\otimes\mathrm{Unif}(6)\right\|_{\TV}.
\]
The pair is a homogeneous chain. Its update applies a uniform nonidentity power on the scheduled face and samples the next face by \eqref{rule}. The product reference is invariant. Hence
\begin{equation}\label{forever}
 d_{n+j}\le D_{n+j}\le D_n\qquad(j\ge0).
\end{equation}
A bound on $D_{20}$ will settle the all-later question without assuming monotonicity of the cube distances.

Condition on $F_{n+1}=f_0$. In reverse order the inverse moves have the law of a word started with preceding face $f_0$, by symmetry of $Q$. We give a formula for reweighting solutions under this condition. All products below are formal series before extracting degree $n$ and dividing by the same input denominator as in Proposition~\ref{weights}.

\begin{proposition}\label{next}
Write $W(w)$ for \eqref{word} and let $L_1,L_2$ be the two parts of $L$ according to the starting face on the axis. Split $S=S_1+S_2$ in the same way. Write $L_1-L_2=d(S_1-S_2)$, where
\[
 [t^k]d=(D_0-P_0)(4P_0)^{k-1}(y_i x_j-x_i y_j)
\]
with $i,j$ as in Proposition~\ref{weights}. Put $\psi(e)=1$, $\psi(S)=2$, $\psi(T)=-3$, extended linearly. For a nonempty word with first axis $a$, let $q_1,q_2$ be the probabilities from $f_0$ to the two faces on $a$, $q=q_1+q_2$. Denote the tail after the first block by $w'$. Let $\xi$ equal $1,-1,0$ for a first block on face one, on face two, or on both. The conditional series is
\begin{equation}\label{cond}
 3\{q+(1-3q)u\}W(w)
  +3(q_1-q_2)\xi\,d\,\frac{\psi(f)}{1+\psi(L)} W(w').
\end{equation}
For the empty normal word it is unchanged.
\end{proposition}
\begin{proof}
Conditioning changes the initial face weight by a factor $6q_j$ on face $j$ of each axis. Its first run contributes $6q_j L_j(1+L)^{-1}G$, in the copy for that axis. The symmetric part is $3q A_aG$ there. At $w$ the coefficient of $A_aG$ is $(1-2u)W(w)$ for the first axis, and $uW(w)$ otherwise. For the difference use
$(S_1-S_2)B=\psi(B)(S_1-S_2)$ for $B=e,S,T$, by single-factor multiplication. Its contribution vanishes off the first axis since the identity coefficient after multiplication by $f$ is zero. This gives \eqref{cond}. Symmetry handles the empty word.
\end{proof}

For the joint upper observation repeat the move-20 calculation separately for each $f_0$ using \eqref{cond}, then average the six positive shortfalls. This is essential because taking the positive part after averaging tests only the cube. By convexity the mean is at least $D_{20}(r_0)$. The coupling debit for this test includes the next face and remains below $10^{-12}$.

\subsection{The lower observation at 19}
On the selected cube let $z$ be the short sum with weights $Nw_{19}$ and put $h=(1-z)_+$. Use zero before control adjustment if the root stopped early, reached its list cap, or had no one-letter queries. The early stopping conditions are a solution through 15, at least six solutions at 16, or one solution at 16 with at least three doubles. The list cap is 32 per length. Otherwise the first-trial set contains $k=4,8$ or $12$ distinct uniform first moves. For each of the 18 possible first moves, define $a_j$ as the weight of the length-19 solutions returned with that prefix, clipped at $h$. Set it equal to $h$ if the suffix list reaches 96. Compute \eqref{loo} with $m=18$ on the observed subset. Multiply by $0.35$ when $k=4$. The choice of $k$ and the pre-query skip depend only on root information.

To reduce variance, write $v_i$ for the four-vector of sticker-pair scores defined by the integer vectors in \cite[experiment, DETAILS.md]{archive}. Explicitly each row $(j,d,v)$ contributes $2^{-40}d\langle v,g_i v\rangle$ to component $j$, where the cube permutes the $24\times24$ sticker pairs. For each member of the group put
\[
 H_i=\left[0.31-0.14z_i-10^{-4}(142,72,66,52)\cdot v_i\right]_{0}^{0.75},
\]
where brackets denote clipping. Add $8^{-1}\sum_i[H_i-H_J]_{-0.5}^{0.5}$ to the raw observation for chosen index $J$. The mean adjustment is zero by antisymmetry. Let $Y_{19}$ denote the adjusted observation.

\subsection{What the independent audit must check}
For a normal word $w$ sampled by reducing an independent 19-step word, set up the search on the cube it solves. If $|w|\le18$, search that exact length with cap 32. If $|w|=19$, perform its first move and query the 18-move suffix with this preceding move and cap 96. In either case count a miss if the target is absent and the list is below cap. Write $\eta$ for the probability of this event. A full root list causes a skip and a full suffix list pays $h$, so neither requires an exhaustive search.
\begin{proposition}\label{credit}
Suppose the search map used for each archived query agrees with that in the independent audit, including its work budget. Then
\[
 \E Y_{19}\le d_{19}(r_0)+\eta .
\]
\end{proposition}
\begin{proof}
For each active cube, replacing the incomplete root and suffix lists by complete lists can reduce the positive deficit by at most the missed weight, counting $Nw_{19}$ per missed word. Clipping a term at $h$ preserves the positive part, and saturation at a list cap only reduces it. For an inactive cube zero is already a lower bound. Apply Lemma~\ref{hold} and average over uniform cubes. The factor $N$ cancels, since each normal word solves precisely one cube. Summing the missed weights now gives at most $\eta$. The group adjustment does not change the mean.
\end{proof}
\section{A two-sample test and the evidence for 20 moves}
The following way to combine a search and its audit avoids choosing a numerical allowance for search bias. The observation and audit need not have comparable variances.

\begin{lemma}\label{audit}
Suppose independent identically distributed observations $Y_i$ satisfy $\E Y_i\le t+\eta$ under the null, where $0\le\eta\le1$. Independently run Bernoulli probes with failure probability $\eta$. Fix nonnegative stakes $b$ with $1+b(Y_i-t)\ge0$ and $b\le b_*$. At index $i$ require that the first $\lceil b_*i\rceil$ probes have no failures. The probability of ever satisfying this requirement with
\[
 \av_b\prod_{j\le i}(1+b(Y_j-t))\ge M
\]
is at most $1/M$. Here the average is over a finite fixed grid and $M>1$.
\end{lemma}
\begin{proof}
For the true $\eta<1$ divide each observation factor by $1+b\eta$ and multiply by $\one_{\mathrm{success}}/(1-\eta)$ for each required probe, processing the two streams in this deterministic order. Each product and their average are nonnegative supermartingales starting at one. When the probes succeed, $(1+b\eta)^i(1-\eta)^{\lceil b_*i\rceil}\le1$ by taking logarithms. Ville's inequality \cite{bet} gives the claim. For $\eta=1$ and $b_*>0$ the required probes cannot succeed. Zero stakes give a constant process.
\end{proof}

\subsection{Products and bounds}
For each lower test use factors $1+b(Y-1/4-10^{-12})$ and for each upper test $1+b(1/4-10^{-12}-Y)$. Average the products as in Lemma~\ref{audit}, a bounded-mean betting test \cite{bet}. Only move 19 needs probes. For it apply Proposition~\ref{credit} and Lemma~\ref{audit} with $t=1/4+10^{-12}$ and $b_*=0.4$. For the other tests use the ordinary supermartingale bound without probes. The null in each case is the reverse weak inequality at the algebraic rule.

We check nonnegativity even for the signed observation. In \eqref{loo} with $m=18$, for $s\le h$ the raw value is at least $-(18-k)h/k$ before scaling. If $s>h$, a selected term has $a_j>s-(k-1)h/18$. For $k=4,8$ this exceeds $s/2$ so at most one term is selected. Also $h-s-(18-k)a_j\ge-(19-k)a_j$. Thus the lower bound is $-(19-k)h/k$ before scaling. For $k=12$ any selection requires $s<(1+11/18)h$ and the bound is $-7s/12$. With the factor $0.35$ at $k=4$ these cases give $-11/8$ overall. The adjustment costs at most $7/16$. This suffices for the stated stakes.

\begin{center}\small
\begin{tabular}{llrrr}\toprule
Alternative & Stakes & Mean & Standard error & Peak at least\\\midrule
$d_{18}>1/4$ & $.03,.06,.10$ & .309273 & .005078 & $6.05\cdot10^{36}$\\
$d_{19}>1/4$ & $.10,.20,.30,.40$ & .267421 & .002658 & $145\,682\,118$\\
$d_{20}<1/4$ & $.20,.40,.70,1$ & .224644 & .003120 & $3.42\cdot10^{12}$\\
$D_{20}<1/4$ & $.20,.40,.70,1$ & .233796 & .003002 & $395\,988$\\\bottomrule
\end{tabular}
\end{center}
These means describe the observations, not unbiased estimates of the distances. Standard errors are descriptive. The calculations use integer weights, round observations against the alternative at $10^{-14}$ and round each product down at $10^{-80}$. The four peaks occur at indices $37\,289$, $4\,669$, $4\,667$ and $4\,667$. At 19 there were 216 skips and no active suffix list of size 96. The peak requires only $1\,868$ successful probes. In $4\,096$ independent checks there were no uncovered misses. Of the 111 full lists, 65 omitted the target. No query exceeded the work limit. A full list is covered by the skip or saturation convention.

For the single claim $\tau=20$, if it is false, at least one of the first three nulls holds. Taking the largest reciprocal peak thus gives a fixed-procedure $p$-value bound of $6.87\cdot10^{-9}$, even with shared data. For the stronger claim
\begin{equation}\label{claim}
 d_n>1/4\quad(0\le n<20),\qquad
 d_n<1/4\quad(n\ge20),
\end{equation}
use the first two tests and the last one, together with \eqref{forever}. The analogous bound is $2.53\cdot10^{-6}$. This intersection--union reasoning is also described by Qu for the 27-move problem \cite{report}. No simultaneous confidence region for the four distances is asserted.

\subsection{Scope of the evidence}
The procedure assumes the recorded sampling law, independent fair random bits and the same deterministic search for the archived and audit queries. All credited words were replayed independently on sticker coordinates. The audit used rejection sampling of fresh 19-move inputs and a local x86 implementation of the search in \cite{archive}, retaining its $20\,000\,000$ work limit. The first 96 root rows of b and all 252 one-letter queries for its first 24 selected cubes agreed byte for byte with the original records. A finite replay cannot certify equality on all inputs. An independent check of \eqref{word} and \eqref{cond} enumerated every raw path through five turns at $r=2/11$.

This is a retrospective analysis. Batch a was used for development. The 19-move statistic was designed after looking at the 18- and 20-move results, with its coefficients fixed before evaluating that statistic on b, c and u01. A separate attempt at direct enumeration stopped after 72 completed targets. The unadjusted sample mean was $0.2591$. These targets contribute no observations to the table. The original audit plan used a debit of $0.005$ and a zero-miss test. At that debit the lower peak at 19 was at least $28\,677$. Lemma~\ref{audit} and the joint test were developed during the audit. The bounds above describe the indicated procedures if fixed in advance. They do not correct for exploratory choices across analyses. We regard \eqref{claim} as statistical evidence. The first crossing remains open.

\paragraph{Subsequent prospective check.}
A separate experiment \cite{prospect} fixed its procedure privately before generating 1536 fresh rows. It used one search implementation throughout and a different sampling and control design. The lower test at 18 and both upper tests at 20 crossed 100. The lower test at 19 peaked at $4.6453$, so the primary test did not reject, with $p$-value $.215270$ rounded up. Its secondary gate remained closed. The studies are not pooled. In particular the small retrospective reciprocal peaks cannot be read as prospective significance levels.

\clearpage
\section{Reproduction notes}
The companion verification files use \texttt{weights.py} for integer series and \texttt{future.py} for the face-conditioned coefficients. At each degree we check normalization against \eqref{number}. At every word type the sum of the six conditional weights must be six times the unconditional weight. An independent recursion on the oriented slots in \texttt{marked\_edge.py} tests the cubic pole calculation.

The script \texttt{experiment.py} reads the two root rows in each pair using the uniform-state label, and uses the stored choice within each group. Its move table rotates sticker coordinates, independently of the search code. The script \texttt{heldout.py} computes \eqref{loo} using rational arithmetic. The saved audit records contain each raw input, its normal form, the query cube after removing any prefix, the search counters and every returned word. The verifier checks the reduction, the target, the returned solutions and the cap logic. It does not require the large pruning tables. Regenerating the solver output is a separate check.

The spectral check in the public archive \cite{archive} compared 1168 supplied records in twenty files. We rely on the cited comparisons in Qu's paper. We did not regenerate the full recurrence tables. The symbolic check in \texttt{algebra.py} recomputes the resolvent on each pair of face eigenvalues, the cubic, the discriminant and the residue multiplier.

\noindent The \href{https://github.com/long-mathematics/rubiks-cube-analysis/tree/bac637534cd976be137ee0a16e45a917c99992ff/checks/memory}{verification files} and \href{https://github.com/long-mathematics/rubiks-cube-analysis/tree/bac637534cd976be137ee0a16e45a917c99992ff/checks/trial}{prospective trial records} are archived with the paper.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex developed the arguments and experimental analysis, adapted the search to x86, ran the checks and drafted the manuscript.

A second pass with Codex checked the proofs and computations, including the symbolic identities and the subsequent trial records, and revised the text.
\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{9}
\bibitem{cx} S. M. Cioab\u a and P. Xu, \href{https://arxiv.org/abs/1506.01419v1}{Mixing rates of random walks with little backtracking}, 2015.
\bibitem{hough} B. Hough, \href{https://arxiv.org/abs/2612.35427v1}{Cut-off for the $n\times n\times n$ Rubik's cube walk}, 2026.
\bibitem{edges} C. D. Long, \href{https://github.com/long-mathematics/rubiks-cube-analysis/blob/bac637534cd976be137ee0a16e45a917c99992ff/papers/edges/main.pdf}{The leading error in Rubik's Cube scrambling and its signed cycle statistics}, companion manuscript, 2027.
\bibitem{prospect} C. D. Long, \href{https://github.com/long-mathematics/rubiks-cube-analysis/blob/bac637534cd976be137ee0a16e45a917c99992ff/papers/prospect/main.pdf}{A prospective test of twenty-move mixing on Rubik's Cube}, companion manuscript, 2027.
\bibitem{qu} Y. Qu, \href{https://arxiv.org/abs/2612.50472v1}{Rubik's Cube Scrambling: 3, 9, and 27}, 2026.
\bibitem{archive} Y. Qu, \href{https://github.com/quyanlin/cubemix-27/tree/896f45bab91c5f3764c4f638a9043a077db4b849}{Cube mixing experiment, design, search and records}, commit \texttt{896f45b}, 2026.
\bibitem{report} Y. Qu, \href{https://github.com/quyanlin/cubemix-27/blob/896f45bab91c5f3764c4f638a9043a077db4b849/sampling/experiment/results/REPORTING.md}{Reporting level for the quarter threshold}, commit \texttt{896f45b}, 2026.
\bibitem{qry} Y. Qu, T. Rokicki and H. Yang, \href{https://arxiv.org/abs/2410.20630v1}{Rubik's Cube scrambling requires at least 26 random moves}, 2024.
\bibitem{bet} I. Waudby-Smith and A. Ramdas, \href{https://arxiv.org/abs/2010.09686v7}{Estimating means of bounded random variables by betting}, 2022.
\end{thebibliography}
\end{document}